\documentclass[11pt,a4paper]{article}
\usepackage[top=23mm,bottom=23mm,left=26mm,right=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,fancyhdr,microtype}
\definecolor{sea}{HTML}{00685F}
\usepackage[colorlinks,allcolors=sea,pdfauthor={Zhongpai Gao}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{cor}[lemma]{Corollary}

\newcommand{\OO}{\mathcal O}

\newcommand{\EE}{\mathbb E}
\newcommand{\pp}{\mathfrak p}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}

\newcommand{\eps}{\varepsilon}
\newcommand{\Nm}{\mathrm N}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\re}{\operatorname{Re}}

\newcommand{\bR}{\mathcal R}
\newcommand{\bJ}{\mathcal J}
\newcommand{\NmA}{\Nm\mathfrak a}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fb}{\mathfrak b}
\newcommand{\fO}{\mathcal O_K}

\title{\bfseries Zeros of Real Quadratic Hecke Characters\\as Power and Height Vary}
\author{Zhongpai Gao}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Consider the first $P$ positive powers of a fixed unitary Hecke
character of a real quadratic field. Assume that the character
has infinite order, is unramified at the finite places and is
trivial on positive rational principal ideals.

For $1\le P\le H$ we count the zeros with real part at least
$5/6$ and ordinate of absolute value at most $H$. The count,
including multiplicity, is
\[
  \ll_\varepsilon H^\varepsilon
                 \max\{H^{6/11},(PH)^{3/10}\}.
\]
At $H=P^{5/3}$ at most $O_\varepsilon(P^{10/11+\varepsilon})$
powers can have such a zero. The exceptional proportion tends to
zero up to height $P^a$ for each fixed $a<11/6$. The first power
may remain exceptional throughout.

A local second moment on the two real embeddings bounds the
population of each frequency cell. We control the sum of the
squares of these populations, which bounds their sum. The
signed sum over lattice shifts gives a phase depending on a
product of two field elements. A second Poisson summation separates the zero vector,
which we sum over cell centers, from the nonzero vectors,
which we count by the field norm. We apply the bound to a signed
average of large prime factors of quartic norms.
\end{abstract}

\section{Results}
How far up the critical strip can one follow most powers of a
real quadratic Hecke character? At real part $5/6$ the count
in \eqref{rect} below reaches the size of the family when the
height is $P^{13/8}$. We recover a power saving at that height
by exploiting the coefficients of the detector on the original
ideal lattice.

Let $K$ be a fixed real quadratic field and let $\chi$ be an
infinite-order unitary Hecke character of $K$, unramified at finite
places and trivial on positive rational principal ideals. For $P,H\ge1$, put
\[
 N(\sigma;P,H)=\sum_{1\le k\le P}
   \#\{\rho=\beta+i\gamma:L_K(\rho,\chi^k)=0,\
               \beta\ge\sigma,\ |\gamma|\le H\},
\]
counting multiplicities. For example in $\QQ(\sqrt2)$ we may take
\[
       \chi((\alpha))=|\alpha/\alpha'|^{i\pi/\log(1+\sqrt2)},
\]
where the prime on $\alpha$ denotes the other embedding.
\begin{thm}\label{a}
For $1\le P\le H$, $H\ge2$, every fixed $19/23\le\sigma<1$ and $\eps>0$,
\begin{equation}\label{rect}
 N(\sigma;P,H)\ll_{K,\chi,\sigma,\eps}
 H^\eps\big(H^{r(\sigma)}+P H^{s(\sigma)}\big),
\end{equation}
where
\[
 (r(\sigma),s(\sigma))=
 \begin{cases}
   \displaystyle\left(\frac{8(1-\sigma)}{11\sigma-7},
               \frac{19-23\sigma}{11\sigma-7}\right)
             &\text{if } 19/23\le\sigma\le5/6,\\[8pt]
   \displaystyle\left(\frac{8(1-\sigma)}{3-\sigma},
               \frac{9-11\sigma}{3-\sigma}\right)
             &\text{if } 5/6\le\sigma<1 .
 \end{cases}
\]
In particular
\[
        N(5/6;P,H)\ll_\eps H^\eps(H^{8/13}+P H^{-1/13}).
\]

For every $\eps>0$ there exists $\xi>0$ such that
\begin{equation}\label{newrange}
 N(5/6-\xi;P,H)\ll_{K,\chi,\eps} H^\eps
       \max\{H^{6/11},(PH)^{3/10}\}\qquad(1\le P\le H).
\end{equation}
\end{thm}

\paragraph{Choosing the height.}
For any $P,H\ge1$ we may replace the height in \eqref{newrange}
by $T=\max(2,H,P)$. Thus at $5/6$ itself
\begin{equation}\label{envelope}
 N(5/6;P,H)\ll_\eps T^\eps \max\{T^{6/11},(PT)^{3/10}\}.
\end{equation}
For comparison, increasing $H$ to at least $P^{13/9}$ in
\eqref{rect} gives $\max\{P^{8/9},H^{8/13}\}$ up to the loss.
The table gives the exponents of $P$ in these two bounds.

\begin{center}
\begin{tabular}{lccccc}
\toprule
Height & $P^{11/9}$ & $P^{3/2}$ & $P^{13/8}$ & $P^{5/3}$ & $P^{11/6}$\\
\midrule
From \eqref{rect} & $8/9$ & $12/13$ & $1$ & $40/39$ & $44/39$\\
From \eqref{envelope} & $2/3$ & $9/11$ & $39/44$ & $10/11$ & $1$\\
\bottomrule
\end{tabular}
\end{center}

We group zeros by the power and the ordinate. For \eqref{rect}
we repeatedly compare a group of points at two lengths using the
functional equation. For \eqref{newrange}, the key extra input
is the form of the coefficients in the long detecting sums.
Section~\ref{longheight} keeps the two frequencies on each
generator together while changing from individual points to cells.

\begin{cor}\label{range}
At $H=P^{3/2}$ all but $O_\eps(P^{9/11+\eps})$ powers
$1\le k\le P$ have no zero with $\beta\ge5/6$ and $|\gamma|\le H$.
At that height each fixed $\sigma>19/23$ also gives a power
saving for the number of exceptional powers at $\beta\ge\sigma$.
More generally, given any $0<a<11/6$, there is a $c>0$ such that
outside $O(P^{1-c})$ powers there are no zeros with
$\beta\ge5/6-c$ and $|\gamma|\le P^a$.
\end{cor}
\begin{proof}
For the middle assertion use \eqref{rect}. Both exponents of
$P$ equal one at $19/23$ and strictly decrease up to $\sigma=1$.
For the first assertion use \eqref{envelope}. For the last
put $a'=\max(a,1)$ and use \eqref{newrange} at $H=P^{a'}$.
Take $\eps$ small enough that
$\max(6a'/11,3(1+a')/10)+a'\eps<1$ and take $c$ no larger
than both the remaining gap and $\xi(\eps)$.
\end{proof}

For the application, let $M$ be real and let $\bR_k(M)$ be the
off-diagonal signed average in \cite[Theorem C]{J} for $\chi^k$.
Section~\ref{application} recalls the definition.
\begin{thm}\label{b}
Fix $0<b<A$. In each bound the exceptional set is independent
of the scale $M$ in the indicated range.
\begin{enumerate}
\item For every nonzero real $w\in C_c^\infty((1/2,1))$ and
$0<\lambda<1$, apart from $O_\eps(P^{1-\lambda/(2-\lambda)+\eps})$
powers $1\le k\le P$,
\begin{equation}\label{signed}
      \bR_k(M)\ll M^\lambda\log^2(2P)\qquad(P^b\le M\le P^A).
\end{equation}
\item For every $0<a_0<3/2$ there is a fixed smooth nonzero weight
$w$ such that, apart from $O_\eps(P^{68/71+\eps})$ powers,
\begin{equation}\label{example}
 \bR_k(M)\ll M^{33/50}\log^2(2P)
               \qquad(P^b\le M\le\exp(P^{a_0})).
\end{equation}
For the same weight and each $\eta>0$, the upper bound
$O(M^{15/23+\eta})$ holds there outside $O_\eta(P^{1-c_\eta})$
powers with $c_\eta>0$.
\item Given $0<a_0<11/6$, one can choose a fixed smooth nonzero
weight $w$ and $c>0$ such that, outside $O(P^{1-c})$ powers,
\begin{equation}\label{long}
        \bR_k(M)\ll M^{2/3-c}
           \qquad(P^b\le M\le \exp(P^{a_0})).
\end{equation}
\end{enumerate}
The fixed data, the weight and the range parameters may enter
the constants.
\end{thm}
The exceptional indices may include $k=1$ for every $P$.
The assertions are about a varying power and a finite range of
ordinates. No conclusion for a particular power at every height
follows by sending $P$ to infinity.

\paragraph{Comparison.}
The square-range estimate of Coleman, as stated in
\cite[Theorem 2.6]{KOP}, gives the exponent $5(1-\sigma)$
in degree two when the angular parameters and the height both
range up to the same bound, apart from logarithms. At $\sigma=5/6$
it gives $H^{5/6}$ up to logarithms. Taking the square containing
$P=H^{2/3}$ does not give an exceptional set of size $o(P)$.
A closer comparison is \cite[Proposition 3.1]{Windows} with a
fixed modulus, under the inputs used there. It gives $H^{2/3+\eps}$
at $5/6$. Indeed one may restrict to ideals prime to a fixed odd
modulus and prescribe signs. The unit condition in \eqref{infty}
puts the frequencies of $\chi^k$ on the corresponding grid,
with angular range $O_\chi(P)$. At $P=H^{2/3}$ this bound is of
order $P$ up to the loss. Here \eqref{rect} saves a power of $P$.
For $P=H$, \eqref{newrange} gives $H^{3/5+\eps}$ at $5/6$.

For traces in large-value estimates for Dirichlet polynomials
see \cite{GM}. The distinction between pair energies and cycle
products in \cite[Theorem 2.8]{SAC} and \cite[Section 1]{LL}
motivated our study of the phases. In the proof below it suffices
to keep the complex sum over shifts through the change of
variables. We then bound the new Gram matrix by absolute row sums.
No cohomological comparison is used.

For the Gaussian analogue see Stucky \cite[Section 5]{Stucky},
especially (5.6). The method uses the
classical zero detector, large values inequality and functional
equation. We include the details of the estimates needed for this
family. The comparison with a fixed angular character twisted by
finite-order characters is also useful. In \cite[Lemma 4.3]{Liu}
the quotient of two twists has finite order. Here the quotient
is another power of $\chi$ and need not have finite order.

\section{Analytic preliminaries}
We use the standard analytic theory of primitive Hecke functions
\cite[Chapters 5 and 10]{IK}. On principal ideals $\chi$ has the
form
\begin{equation}\label{infty}
    \chi((\alpha))=
       \operatorname{sgn}(\alpha_1)^{e_1}
       \operatorname{sgn}(\alpha_2)^{e_2}
       |\alpha_1/\alpha_2|^{i\tau}
\end{equation}
with $\tau\ne0$ and $e_j\in\{0,1\}$. Indeed triviality on positive
rational ideals makes the sum of the two real parameters zero.
If both vanished the character would factor through a finite
narrow class group. Thus $L_m(s)=L_K(s,\chi^m)$ is entire for
$m\ne0$. Write
\[
    L_m(s)=\mathcal X_m(s)L_{-m}(1-s).
\]
The finite conductor is one. From the two real gamma factors, with
parameters $\pm m\tau$ and parities $me_j\bmod 2$, we have
\begin{align}
 |\mathcal X_m(1/2+iv)|&=1,\label{critical}\\
 |\mathcal X_m(-A+iv)|&\ll_A
                  (2+|m|+|v|)^{1+2A}\qquad (A>0).\label{left}
\end{align}
The ratio is holomorphic for $\re s\le1/2$. The same facts
hold for $m=0$, with the standard meromorphic functional equation
for $\zeta_K$. The number of nontrivial zeros in a unit interval
of ordinates centered at $t$ is $O(\log(2+|m|+|t|))$, uniformly by
Jensen's formula about $2+it$, using absolute convergence there
and the polynomial strip bound on a fixed larger disk.

\section{Detecting a zero by a large value}
All annular functions below have support in compact subintervals of
$(0,\infty)$. Choose a fixed smooth dyadic partition of unity
$\sum_{D} W(v/D)=1$ on $v>0$ with $D$ running over powers of two
and $\operatorname{supp} W\subset[1/2,2]$. Let
\[
  S_D(a;k,t)=\sum_{\fa}a_\fa\chi^k(\fa)
                         (\NmA)^{-it} W(\NmA/D)
\]
where $W$ can be chosen to be a smooth square by dividing
the square of a bump by its dyadic periodization, and
$a_\fa=1$ or $a_\fa=\mu_K(\fa)$.

\begin{lemma}\label{detect}
For sufficiently small fixed $\eta>0$ put $\lambda_0=\eta/100$.
For $P\le H$ and fixed $1/2<\sigma<1$, if $\rho=\beta+i\gamma$ is counted by $N(\sigma;P,H)$, then,
for sufficiently large $H$, there are a dyadic $D$, a coefficient
choice as above and a real $t$ with
\begin{equation}\label{large}
 H^{\lambda_0}\le D\le H^{1+\eta},\qquad
 |t-\gamma|\le H^\eta,\qquad
                 |S_D(a;k,t)|\ge D^{\sigma-\eta}.
\end{equation}
The choice $a=\mu_K$ requires $D\le4H^{1/4}$.
\end{lemma}
\begin{proof}
Suppose all such sums are smaller. Choose a smooth $V$ equal to
one on $[0,1]$ and zero on $[2,\infty)$. Let $X_0=H^{1/4}$ and put
\[
  M_0=\sum_\fa \mu_K(\fa)\chi^k(\fa)(\NmA)^{-\rho}V(\NmA/X_0),
  \qquad
  S_0=\sum_\fb \chi^k(\fb)(\Nm\fb)^{-\rho}V(\Nm\fb/H).
\]
In their product the part with the additional factor
$V(2\Nm(\fa\fb)/X_0)$ equals one by ideal M\"obius inversion,
since both original cutoffs are one there. We claim that the rest
is $o(1)$.

Indeed split both variables by $W$ into dyads $D_1,D_2$.
Remove their real powers $D_i^{-\beta}$. All extra weights,
including $1-V(2\Nm(\fa\fb)/X_0)$, have uniformly bounded
derivatives in the two log coordinates on the fixed annuli.
Insert auxiliary smooth cutoffs equal to one there, then use Fourier
inversion in these coordinates. The transforms decay faster than
any power, uniformly. Frequencies greater than $H^\eta$ therefore
cost $O(H^{-10})$ by trivial bounds. Each factor with
$D_i\ge H^{\lambda_0}$ now contributes at most $D_i^{-\eta}$
by the supposition. A shorter factor costs $O(H^{\lambda_0})$.
Since $D_1D_2\gg H^{1/4}$, the resulting bound is $o(1)$ even
after summing the $O(\log^2 H)$ dyads. The M\"obius factor occurs only
in $M_0$, hence its dyads have $D\le4X_0$. The same argument gives
$M_0\ll H^{\lambda_0}\log H$ when the cutoff is handled in one
variable.

On the other hand, Mellin invert $V$ in $S_0$ and move the line
until $\re(\rho+z)=-A$ for a large fixed $A$. The zero at $\rho$
cancels the only pole of $\widehat V(z)=\int_0^\infty V(v)v^z\dd v/v$,
initially defined for $\re z>0$. Apply the functional equation to
$L_k(\rho+z)$ and split the dual series in dyads $D$ with weight $W$.
By \eqref{left} a dyad on this line costs
\[
             O_A\big(H^{1-\beta}(H/D)^A\big).
\]
Here $\widehat V$ is rapidly decreasing away from its pole by
integration by parts. Thus all $D>H^{1+\eta}$ cost $O(H^{-10})$
on taking $A$ large enough. For the remaining individual dyads
move to $\re(\rho+z)=1/2$. This crosses no poles. By \eqref{critical}
the ratio has absolute value one. Apart from the rapidly decreasing
Mellin factor, the absolute bound is now
\[
      H^{1/2-\beta}D^{-1/2}
                 |S_D(1;k,\gamma+\Im z)| ,
\]
where we take $W$ real and conjugate the dual sum. The tail
$|\Im z|>H^\eta$ is negligible. For $D\ge H^{\lambda_0}$ the
remaining bound is at most
\[
 H^{1/2-\sigma+(1+\eta)(\sigma-\eta-1/2)}
                 \le H^{-\eta/2}.
\]
For smaller $D$ the trivial bound is sufficient. We conclude
$S_0\ll H^{-\eta/2}\log H$ and hence $M_0 S_0=o(1)$, contradicting
the direct evaluation.
\end{proof}

\section{Reusing the same points at a new length}
\label{recsec}

Write $\delta=2\sigma-1$. Define
\begin{equation}\label{parameters}
 b_0=\min\left(\frac{1+3\delta}{4},\frac{15\delta-7}{4}\right),
 \qquad d=\frac1{1-\delta+b_0}.
\end{equation}
In the stated range $15/23\le\delta<1$ one has $0<b_0<1$,
$b_0>1-\delta$, and $2d>1$. A parameter $\tau_0>0$ below can be
as small as desired. We take $\eta$ sufficiently small after $\tau_0$.

For each $k$, separate the zeros into lists in which the ordinates
differ by at least $4H^{2\eta}$. The unit-interval count shows that
$O(H^{2\eta}\log H)$ lists suffice, by taking the zeros in order
and assigning the first available list. Multiplicities are included.
Group the detections in each list by common dyad $D$ and coefficient
choice in Lemma~\ref{detect}. The displaced heights at a fixed $k$
still differ by at least $H^{2\eta}$.
Raise each detecting polynomial in such a group to the least positive
integral power $j_0$ with $Z=D^{j_0}\ge H^d$. Then $j_0=O_\eta(1)$
and
\[
                       H^d\le Z\le H^{2d},
\]
since $1+\eta<2d$. The resulting estimates are
\begin{equation}\label{raised}
 \left|\sum_\fa c_\fa\chi^{k_i}(\fa)
                   (\NmA)^{-it_i}\right|\ge Z^{\sigma-\eta}.
\end{equation}
The common coefficients are supported on
$[2^{-j_0}Z,2^{j_0}Z]$ in norm and have squared sum
$O_{\eta,\eps}(Z^{1+\eps})$ for every $\eps>0$ by the divisor
bound for ideals.

Divide $(k_i,t_i)$ into squares of side
\begin{equation}\label{box}
                 B=\min(H,Z^{b_0-\tau_0}).
\end{equation}
We will use only the differences of parameters within a square.
For a fixed nonempty square let $R$ be its number of points.
For any fixed real smooth annular weight $W_0$ define
\begin{align*}
 G_{ij}(L;W_0)&=\sum_\fa W_0(\NmA/L)^2
       \chi^{k_i-k_j}(\fa)(\NmA)^{-i(t_i-t_j)},\\
 \mathcal G(L;W_0)&=\max_i\sum_j |G_{ij}(L;W_0)|.
\end{align*}
The matrices are Gram matrices on precisely these $R$ points.
Their operator norms are at most their maximum absolute row sums.

\begin{lemma}\label{row}
For $1/4\le L\le H^5$ we have
\begin{align}
 \mathcal G(L;W_0)\ll_{\eta,\eps,W_0}\ %
 L+H^\eps L^{1/2}R^{3/4}
      \sup_{1/2\le Y\le H^\eta B^2/L}
          \mathcal G(Y^2;W_1)^{1/4} .\label{gram}
\end{align}
Here $W_1$ is fixed and smooth, equal to one on $[1/4,4]$ and
supported on $[1/8,8]$. The supremum over an empty set means zero.
One may also take $W_0=W_1$.
\end{lemma}
\begin{proof}
The diagonal is $O_{W_0}(L)$. Fix $i$. For $j\ne i$ put
$m=k_i-k_j$, $v=t_i-t_j$. Then $|m|,|v|\le B$, and $m=0$ implies
$|v|\ge H^{2\eta}$. Mellin inversion for $G_{ij}$ gives the
integrand $\widehat{W_0^2}(s)L^s L_m(s+iv)$.
Move to $\re s=-A$. If $m=0$ the residue at $1-iv$ is negligible
to arbitrary order in $H$ by rapid decay and the spacing.
Use the functional equation and divide the dual series into dyads
$Y$ by the smooth partition $W$ used in the detector.
By \eqref{left} each such dyad costs
\[
                  O_A(B(B^2/(LY))^A).
\]
Discard $Y>H^\eta B^2/L$ at an arbitrarily small total cost by
choosing $A$ sufficiently large. The resulting errors are summable
over $j$ since there are $O(P H\log H)$ original zeros.

Move the integral for each retained dyad separately to $\re s=1/2$.
The absolute value of the functional equation factor is one.
After conjugating the dual sum an upper bound is
\[
 \ll L^{1/2}\int_\RR
  |\widehat{W_0^2}(1/2+iu)|
  \left|\sum_\fa W(\NmA/Y)\chi^{k_i-k_j}(\fa)
            (\NmA)^{-1/2-i(t_i-t_j+u)}\right|\dd u .
\]
Fix $i,u,Y$, and denote the inner polynomial by $P_j$.
Squaring the polynomial before summing over $j$ gives
\[
 P_j^2=\sum_\fb c'_\fb\,
           \chi^{-k_j}(\fb)(\Nm\fb)^{it_j},\qquad
  c'_\fb=
  \frac{\chi^{k_i}(\fb)}{(\Nm\fb)^{1/2+i(t_i+u)}}
   \sum_{\fa\mathfrak c=\fb}
          W(\NmA/Y)W(\Nm\mathfrak c/Y).
\]
The coefficients are independent of $j$, are supported on
$[Y^2/4,4Y^2]$ in norm, and have squared sum $\ll_\eps H^\eps$
by the ideal divisor bound. Insert $W_1(\Nm\fb/Y^2)$, which is one
on this support. The matrix of the new evaluations has Gram matrix
$\overline{G(Y^2;W_1)}$. In particular its row sum concerns the
original points, since the common shift cancels. Including $j=i$
only in this upper bound, we obtain
\[
         \sum_{j\ne i}|P_j|^4\ll_\eps H^\eps\mathcal G(Y^2;W_1).
\]
For each dyad we now have
$\sum_{j\ne i}|P_j|\le R^{3/4}(\sum_{j\ne i}|P_j|^4)^{1/4}$.
The Mellin weight is integrable. Summing the $O(\log H)$ dyads
and shrinking the initial $\eps$ gives \eqref{gram}. This also explains why a new family
of differences need not be counted at the next step.
\end{proof}

\begin{lemma}\label{iterate}
For each fixed integer $n\ge1$ define
\[
 u_0=1,\quad v_0=0,\quad
 u_{j+1}=(1-u_j)/2,\quad v_{j+1}=u_j+v_j/4 .
\]
For $1/4\le L\le H^5$,
\begin{equation}\label{iter}
 \mathcal G(L;W_0)\ll_{\eta,n,\eps,W_0} H^{C_n\eta+\eps}
 \left(
   \sum_{j=0}^{n-1}R^{1-4^{-j}}L^{u_j}B^{v_j}
           + R L^{u_n} B^{v_n}
 \right)
\end{equation}
where one may take $C_0=0$, $C_{n+1}=C_n/4+1/2\le2/3$.
\end{lemma}
\begin{proof}
At depth zero use $\mathcal G(L;W_0)\ll R L$.
Apply Lemma~\ref{row} inductively. Each new argument satisfies
$1/4\le Y^2\le H^{2\eta}B^4/L^2\le H^5$ for $H$ sufficiently
large. All $u_j$ lie between zero and one. Hence after taking
a fourth root we may substitute the upper bound for $Y^2$.
This adds at most $1/2$ to the coefficient of $\eta$ in the
exponent of $H$, after dividing the previous coefficient by four.
Use $\eps/2$ in the row estimate at each step.
The term $L^{u_j}B^{v_j}$ at the next argument then produces
\[
     L^{1/2}(H^{2\eta}B^4/L^2)^{u_j/4}B^{v_j/4}
        =H^{\eta u_j/2} L^{u_{j+1}}B^{v_{j+1}} .
\]
The power of $R$ changes by $e\mapsto3/4+e/4$ and stays one
for the final term. The diagonal adds the $j=0$ term. This proves
\eqref{iter} with a finite number of steps.
\end{proof}

\section{Closing the count}
\begin{proof}[Proof of \eqref{rect} in Theorem~\ref{a}]
Take $W_0$ equal to one on the support ratios in \eqref{raised}.
By the operator norm bound for the evaluation matrix,
\[
    RZ^{2\sigma-2\eta}\ll_{\eta,\eps}Z^{1+\eps}\mathcal G(Z;W_0).
\]
We give the details of the finite iteration because control of the
last term determines the admissible size of a square. Direct induction
gives
\begin{equation}\label{uv}
 u_j=\tfrac13+\tfrac23(-1/2)^j,\qquad
       u_j+\tfrac34 v_j=\tfrac23+\tfrac13\,4^{-j}.
\end{equation}
For every $j\ge1$,
\begin{equation}\label{ratio}
       v_j\ge1/4,\qquad
       \frac34\le\frac{1-4^{-j}}{v_j}\le\frac{15}4 .
\end{equation}
The first two steps attain the two endpoints.
\[
\begin{array}{c|rrrr}
 j&1&2&3&4\\ \hline
 u_j&0&1/2&1/4&3/8\\
 v_j&1&1/4&9/16&25/64\\
 (1-4^{-j})/v_j &3/4&15/4&7/4&51/20
\end{array}
\]
For $j\ge3$ put $x=(-1/2)^j$. Then
$v_j=4(1-x)^2/9$ and $-1/8\le x\le1/16$, so
$25/64\le v_j\le9/16$, which suffices. Thus \eqref{parameters} and \eqref{uv} imply
\begin{equation}\label{balance}
         u_j+b_0 v_j\le \delta+(1-\delta)4^{-j}\qquad(j\ge1).
\end{equation}
Indeed the admissible upper bound on $b_0$ at step $j$ is
$3/4+(\delta-2/3)(1-4^{-j})/v_j$.
For $\delta\ge2/3$ its minimum occurs at $j=1$ and equals
$(1+3\delta)/4$. For $\delta\le2/3$ the sign reverses and
$j=2$ gives $(15\delta-7)/4$. At $\sigma=5/6$ the two bounds
agree, giving $b_0=3/4$ and $d=12/13$.

Choose $n$ so that $(1-\delta)4^{-n}<\tau_0/8$.
First suppose $R\ge Z^{1-\delta}$. In \eqref{iter} at $L=Z$,
each term with $1\le j<n$ is at most $R Z^{\delta-\tau_0/4}$
by \eqref{box}, \eqref{ratio} and \eqref{balance}.
The last term is at most $R Z^{\delta-\tau_0/8}$
by the choice of $n$. Only the diagonal $Z$ remains. More
precisely, combining the inequalities and using $H^d\le Z\le H^{2d}$
gives
\[
 R Z^\delta\ll_{\eta,n,\eps,W_0} H^{C'_n\eta+O(\eps)}
                  (Z+R Z^{\delta-\tau_0/8}).
\]
Choose $\eta$ and the auxiliary $\eps$ sufficiently small after
$n$ so the second term can be absorbed for large $H$. The remaining
loss may be made arbitrarily small. We have proved
$R\ll H^\nu Z^{1-\delta}$ for any prescribed $\nu>0$,
also when $R< Z^{1-\delta}$.

There are $O((1+P/B)H/B)$ squares. Put $R_*=2d(1-\delta)$.
If $B=H$, their total costs at most $O(H^{R_*+\nu})$.
Otherwise the bound apart from $H^{\nu+4d\tau_0}$ is
\[
   H Z^{1-\delta-b_0}+PH Z^{1-\delta-2b_0}
         \le H^{R_*}+P H^{R_*-d b_0}.
\]
Both powers of $Z$ are negative, $Z\ge H^d$, and
$1+d(1-\delta-b_0)=2d(1-\delta)$.
Sum over the $O(\log H)$ detecting dyads, the two coefficient
choices and the $O(H^{2\eta}\log H)$ lists. Choose first $\tau_0$
and $\nu$ small relative to the final error exponent, then $n$,
then $\eta$ and all internal losses. This proves \eqref{rect}
upon substituting \eqref{parameters}.
\end{proof}

\section{A longer height range at \texorpdfstring{$5/6$}{5/6}}\label{longheight}

We prove \eqref{newrange}. A smooth detector may be large at many
nearby points. We charge a whole cell of such points to one sum
over lattice shifts. Its size must grow at least linearly with the
population of the cell. After a change to a product variable we
bound the sum of the squares of those populations.

\subsection{Choosing the lengths}

Take $0<\kappa<1/1000$ and $0<\eta<\kappa/1000$ sufficiently
small. Use Lemma~\ref{detect} with $\sigma=5/6-\eta$ and parameter
$\eta$. Keep the separated lists of Section~\ref{recsec}, grouped
by $D$ and coefficient choice. Each detection satisfies
\[
 |S_D(a;k,t)|\ge D^{5/6-2\eta},\qquad
 |t|\le H+H^\eta,\qquad H^{\eta/100}\le D\le H^{1+\eta}.
\]
Write
\begin{equation}\label{cutX}
 X=\max\{H^{9/11},(PH)^{9/20}\},\qquad
 H\le X^{11/9},\quad PH\le X^{20/9}.
\end{equation}
Since $P\le H$, we also have $X\le H^{9/10}$.
Our target, apart from small losses, is $X^{2/3}$. The lengths
$D<X$ will be raised to powers with $X^{4/3}\le Z\le X^2$.
For $D\ge X$ the coefficient is one. We retain the original
length and use the two real embeddings separately.

Here is the local bound from Section~5 in the form we need.
Raise the detections of a group to the same positive integer
power $j=O_\eta(1)$. Suppose $Z=D^j$ lies between $X^{4/3}$
and $X^2$. In any square of side $B=\min(H,Z^{3/4-\kappa})$
in the $(k,t)$ plane we have
\begin{equation}\label{localcount}
                       R\ll H^\kappa Z^{1/3}.
\end{equation}
Indeed Lemmas~\ref{row} and~\ref{iterate} use only the spacing
and the ranges of $B,L$, and the common coefficients following
\eqref{raised} have the required norm for any such $j$.
Hence $R Z^{2/3-4\eta}\ll Z^\eps\mathcal G(Z;W_0)$.
If $R<Z^{1/3}$ we are done. Otherwise divide the terms in
parentheses in \eqref{iter} by $R Z^{2/3}$. By \eqref{uv}
and \eqref{ratio}, each noninitial term is at most
$Z^{-\kappa/4}$, except for an extra $Z^{4^{-n}/3}$ in the last.
Take $4^{-n}/3<\kappa/8$. Since $H\le Z\le H^{9/5}$,
the loss $H^{C_n\eta+\eps}Z^{4\eta+\eps}$ is at most $H^{\kappa/50}$
for internal $\eps<\kappa/1000$. We can absorb all these terms.
The initial term $Z$ gives \eqref{localcount}.

For $D<X$ take the first power reaching $X^{4/3}$.
The lower bound on $D$ gives $j=O_\eta(1)$. If $j=2$ then
$Z<X^2$, and for $j\ge3$ we have $Z<X^{4j/(3(j-1))}\le X^2$.
Summing \eqref{localcount} over the squares costs
\begin{equation}\label{shortprice}
 \ll H^{5\kappa}\big(Z^{1/3}+H Z^{-5/12}+PH Z^{-7/6}\big)
 \ll H^{5\kappa} X^{2/3}.
\end{equation}
For the last two terms use $Z\ge X^{4/3}$ and \eqref{cutX}.

\subsection{Long sums with small analytic conductor}

Suppose henceforth $D\ge X$. For each detection put
\[
       s_1=-t+\tau k,\qquad s_2=-t-\tau k,\qquad
       C=(2+|s_1|)(2+|s_2|).
\]
First take the $R$ points with $C\le X^2$. The functional
equation against the fixed origin shortens their sums. We give
the details since one parameter can be very small.

For these points the left-line estimate used in Lemma~\ref{row}
can be sharpened by keeping the two gamma factors separate.
By Stirling's formula
\[
  |\mathcal X_k(-A+i(t+u))|
  \ll_A C^{1/2+A}(1+|u|)^{1+2A}.
\]
Mellin invert $W$ in $S_D(1;k,t)$ and follow the proof of that
lemma with $L=D$ and $m=k$. There is no pole since $k>0$.
The cost of a dual dyad $Y$ on the left line is
$O_A(X(X^2/(DY))^A)$. Thus we need only
$1/2\le Y\le H^\eta X^2/D$. At the middle line each sum is
bounded, up to a negligible remainder, by
\[
 D^{1/2}\sum_Y\int_{\RR}|\widehat W(1/2+iu)|
  \left|\sum_\fa W(\NmA/Y)\chi^{k}(\fa)
                    (\NmA)^{-1/2-i(t+u)}\right|\dd u.
\]
For fixed $Y,u$ the fourth power sum over these points of
the inner polynomial is $\ll_\eta H^\eta\mathcal G(Y^2;W_1)$.
Indeed, square the polynomial as in Lemma~\ref{row}. The common
coefficient now contains $(\Nm\fb)^{-iu}$, and the same ideal
divisor bound applies. Minkowski's inequality in the fourth norm
and the integrable Mellin weight give
\begin{equation}\label{lowfourth}
   R D^{4/3-8\eta}\ll_\eta H^{2\eta}
             \sup_{1/2\le Y\le H^\eta X^2/D}\mathcal G(Y^2;W_1).
\end{equation}
An empty range rules out any such point.

For this Gram matrix the diagonal costs $O(Y^2)$. To bound each
off-diagonal entry move its Mellin line directly to $-\eta$.
The possible residue is negligible by spacing, and \eqref{left}
and absolute convergence on the dual line give
$O_\eta(H^{1+2\eta})$ since $Y\ge1/2$ and the differences
are $O_\chi(H)$. The resulting term proportional to $R$ in
\eqref{lowfourth} is absorbed since $D^{4/3}\ge H^{12/11}$.
We obtain
\begin{equation}\label{lowprice}
      R\ll_\eta H^{14\eta}X^4 D^{-10/3}
        \ll H^{14\eta}X^{2/3}.
\end{equation}

\subsection{High conductor and the two real embeddings}

For $C>X^2$ both parameters stay large. Their difference is
$O_\chi(P)$, so
\[
 \min_r |s_r|\gg_\chi \min(X,X^2/P)\ge H^{4/5}
\]
for large $H$, using $X^2/P\ge H^{9/10}P^{-1/10}$.
Fix signs and dyads $|s_r|\asymp V_r$, and put
$V=\sqrt{V_1V_2}\ll H$. Cut the $(k,t)$ plane into squares of
side $D$. Within such a square we will show
\begin{equation}\label{blocknew}
                    R\ll H^{4\kappa}(V/D)^2.
\end{equation}
In particular this counts points even when the two real parameters
have opposite signs or very different sizes.

Put $N=\sqrt D$. For each ideal class choose an integral ideal
$\fb$ in the inverse class, so that $\fa\fb=(x)$ with $x\in\fb$.
Conversely each nonzero $x\in\fb$ gives such an integral ideal.
Count each unit orbit once by a compact smooth partition of
unity in $\log|x_1/x_2|$ under translations by the logarithm of
the absolute embedding ratio of a fundamental unit, with a factor
$1/2$ for torsion. Split by signs and reflect to the positive
quadrant. The factors $\chi^{-k}(\fb)(\Nm\fb)^{it}$, the sign
characters and the normalization by $N$ have modulus one.
At each point choose one of these finitely many pieces with
\begin{equation}\label{latticesum}
 |S(s)|\gg D^{5/6-2\eta},\qquad
 S(s)=\sum_{x\in\Lambda}w_0(x/N)
       \exp\big(i s\cdot\log(x/N)\big).
\end{equation}
Here $\Lambda$ is the reflected embedding of $\fb$, $w_0$ is
smooth with compact support in the open positive quadrant, and
the logarithm is coordinatewise. Subdivide the group by the
chosen ideal class and sign pattern. On each part we can now
evaluate the same $S$ at every real vector $s$.

For a fixed ideal lattice, its trace dual or their reflections,
every nonzero vector has absolute coordinate product bounded below
by a positive constant, by clearing denominators in the field norm.
In a rectangle of sides $L_1,L_2$ the first coordinates are
therefore separated by $\gg 1/L_2$. There are $O(1+L_1L_2)$
vectors. In a rectangle $|x_r|\le L_r$ centered at the origin
the number of \emph{nonzero} vectors is $O(L_1L_2)$, since the
presence of even one forces $L_1L_2\gg1$. This distinction will
matter at both Poisson steps.

\subsection{Counting a whole cell with one signed sum}

Set
\[
       Q=D^{1/6}H^\kappa,\qquad J=N/Q.
\]
Partition the $s$ plane into half-open squares of side $J$
centered at $c\in J\ZZ^2$. For each occupied cell let $r_c$
count its detections in the group. Its center has the same
coordinate signs and comparable magnitudes since
$J\le H^{(1+\eta)/3-\kappa}=o(H^{4/5})$.
Differences between any two such centers are $O_\chi(D)$.

Choose a nonnegative Schwartz function $\Psi$ on $\RR^2$,
at least one on $[-1,1]^2$, whose Fourier transform
$\widehat\Psi(z)=\int\Psi(v)e^{-iv\cdot z}\dd v$ is smooth
and compactly supported. One may take a dilated constant multiple
of the squared modulus of the Fourier transform of a smooth bump
of nonzero integral. The points $s$ are separated by a fixed
positive distance, since $\tau\ne0$ and our lists are separated
at each $k$. Indeed, distinct powers differ in $s_1-s_2$
by at least $2|\tau|$. On disjoint small squares about the points apply
the one-dimensional $H^1$ evaluation bound in each variable.
Summing in a cell gives
\begin{equation}\label{cell}
 r_c D^{5/3-4\eta}\ll
 \int_{\RR^2}\Psi((s-c)/J)
        \sum_{\alpha\in\{0,1\}^2}|\partial^\alpha S(s)|^2\,\dd s .
\end{equation}
The evaluation squares have fixed side length. No derivative
of the majorant is required.

Expand the squares, put $y=x/N$ and write
$\ell_h(y)=\log(y+h/N)-\log y$. The right side of
\eqref{cell} is exactly
\begin{equation}\label{diffavg}
     J^2\sum_{h\in\Lambda}\sum_{x\in\Lambda}
          w_h(x/N)\exp(i c\cdot\ell_h(x/N)),
\end{equation}
where
\[
 w_h(y)= w_0(y+h/N)\overline{w_0(y)}
   \widehat\Psi(-J\ell_h(y))
   \prod_{r=1}^2\big(1+\log(y_r+h_r/N)\log y_r\big).
\]
Only positive arguments on the indicated supports contribute.
Thus $|h_r|\ll N/J=Q$ and all fixed derivatives of $w_h$ are
uniformly bounded, because those of $J\ell_h$ are $O(1)$ there.
These weights are independent of the center. Equation
\eqref{diffavg} is nonnegative as a whole, and we keep the complex
terms together within each shift block. The zero shift costs
$O(J^2 D)=O(D^{5/3}H^{-2\kappa})$, negligible even for $r_c=1$.

For $h\ne0$ split by signs and dyadic $|h_r|\asymp U_r$.
We have $Q^{-1}\ll U_r\ll Q$ by the norm bound. Define
\[
 q=\sqrt{U_1U_2},\quad b=q/Q,\quad L_r=V_r U_r/N,\quad
 M_r=V_r U_r^2/D,\quad M=\sqrt{M_1M_2}=Vq^2/D.
\]
Here $b\ll1$ and $\min_r L_r\gg H^{4/5}/(NQ)\gg H^{1/8}$.

\subsection{A product variable with a common phase}

Apply Poisson summation in $x$. At $\xi\in\Lambda^*$ the phase in
coordinate $r$ is
\[
 c_r\log(1+h_r/x_r)-2\pi \xi_r x_r .
\]
Keep only $\operatorname{sgn}\xi_r=-\operatorname{sgn}(c_rh_r)$
and $|\xi_r|\asymp V_r U_r/D$, with fixed sufficiently wide constants
for all centers of the group. This restriction on the dual
lattice is made after Poisson summation. In $x_r/N$ an offending coordinate has
first derivative of size $\gg L_r+N|\xi_r|$, and all higher
derivatives are $O_j(L_r)$. Repeated integration by parts in
every offending coordinate, followed by the rectangle count on
dyadic enlargements, costs $O(H^{-100})$ even after the shift sum.

Set $m_r=h_r\xi_r$. With $y=x_r/h_r$ the stationary point and
the value of the phase are given exactly by
\begin{equation}\label{exactphase}
 y(y+1)=-c_r/(2\pi m_r),\qquad
 F_r(c_r,m_r)=c_r\log(1+1/y)-2\pi m_r y .
\end{equation}
Take the root for which $2y+1$ has the sign of $h_r$. The critical
coordinate $x_r$ is positive, comparable to $N$, and $x_r+h_r>0$.
The phase depends on the product, with the branch fixed throughout
the group.

The integral at $\xi$, including the fixed covolume factor, is
\begin{equation}\label{stationary}
 \frac{D}{\sqrt{L_1L_2}}
 \left\{w_*(c_1/V_1,c_2/V_2;h,\xi)
        e^{i\sum_r F_r(c_r,m_r)}+O(L_1^{-1}+L_2^{-1})\right\}.
\end{equation}
All fixed-order derivatives of $w_*$ in its first two arguments
are uniformly bounded. Indeed, scale $x_r$ by $N$ and the phase by
$L_r$. On a fixed enlarged compact interval the rescaled derivatives
are bounded, the second derivative is bounded away from zero,
and the critical point depends smoothly on $c_r/V_r$ with bounded
derivatives. Apply one-dimensional stationary phase in each
coordinate. For clarity, in one variable the usual change of
variable to a signed quadratic phase near the critical point
is uniform here. Taylor's integral remainder and the curvature
bound give a smooth change with bounded inverse derivatives.
For phase $\pm L_r u^2/2$, Fourier inversion gives the leading
Fresnel factor times the amplitude at zero, with error
$O(L_r^{-3/2})$ by
$|e^{\pm i v^2/(2L_r)}-1|\le v^2/(2L_r)$ in angular frequency $v$.
Away from that point integrate by parts. The leading coefficient
is the amplitude at the critical point times the inverse square roots of the rescaled
curvatures and fixed constants. In particular $w_*$ includes the
full curvature factor after extraction of $D/\sqrt{L_1 L_2}$.
These bounds hold even for very different $U_1,U_2$. With
$z=x_r/N$, the normalized logarithm equals
\[
 \frac{c_r}{L_r}\log(1+h_r/(Nz))
 =\frac{c_r}{V_r}\frac{h_r}{U_r}
       \int_0^1\frac{\dd v}{z+v h_r/N}.
\]
On the enlarged interval the integrand and all fixed derivatives
are bounded uniformly as $h_r/N\to0$. Extend the amplitude by zero, so
points outside its support require no boundary term. For a
nonproduct amplitude expand it in a smooth Fourier series with
separate cutoffs on one larger rectangle fixed for the block. Polynomial losses in the
indices in the two error estimates are summable by rapid decay.
This gives an error $O(L_1^{-1}+L_2^{-1})$ in the braces,
independently of the size of the leading coefficient.

The product $m$ belongs to the fixed lattice of the inverse
different $\mathfrak d_K^{-1}$. Indeed the trace-dual ideal is
$\mathfrak d_K^{-1}\fb^{-1}$, and the two reflections cancel.
For each fixed $m$ there are $O_\eta(H^\eta)$ possible pairs
$(h,\xi)$. The integral ideals $(h)\fb^{-1}$ and
$(\xi)\mathfrak d_K\fb$ have product $(m)\mathfrak d_K$ of
polynomially bounded norm. The ideal divisor bound applies,
and the dyadic conditions on both embeddings leave $O_K(1)$
unit multiples for each divisor. Here $(h)$ and $(\xi)$ refer
to the elements before reflection.

Even if $M_r<1$ for one coordinate, the rectangle count uses
the product $M_1M_2$ and the lower bound for nonzero norms.
There are $O(q^2)$ shifts and $O((Vq/D)^2)$ retained dual points
per shift, giving $O(M^2)$ pairs. Thus after dividing
\eqref{diffavg} by $D^{5/3}$ the trivial cost of this block,
including its scale in \eqref{stationary}, is
\begin{equation}\label{costA}
 A=\frac{D}{Q^2 D^{5/3}}\frac{D}{\sqrt{L_1L_2}}M^2
   =\frac{Vq^3}{D^{7/6}Q^2}=\frac VD H^\kappa b^3 .
\end{equation}
The normalized error in this block is negligible, since
\[
 \frac{A}{\min_r L_r}
 \ll D^{-1/3} H^{2\kappa}\sqrt{\max_r V_r/\min_r V_r}
 \ll H^{-3/11+2\kappa+1/10}.
\]
Thus the error summed over all shift blocks is $o(D^{-4\eta})$.

\subsection{The common coefficient vector}

For each occupied cell choose one shift block where the modulus
of the leading sum after division by $D^{5/3}$ is at least a
constant times $r_c D^{-4\eta}/\log^2 H$. Such a block exists
by \eqref{cell} and the triangle inequality over the
$O(\log^2 H)$ blocks. Fix the block, and write $c_i$ for the
selected centers. Let $\omega(m)$
be a product of two smooth real cutoffs equal to one on the product
ranges, supported on slightly larger signed annuli $|m_r|\asymp M_r$
with uniformly bounded derivatives after rescaling.
For these rows define
\[
 U_{im}=M^{-1}\omega(m)\exp\left(i\sum_r F_r(c_{ir},m_r)\right),
 \qquad m\in\mathfrak d_K^{-1}\cap\operatorname{supp}\omega .
\]
The squared norm of each row is $O(1)$ by the lattice count.

The amplitudes in \eqref{stationary} still depend on the center.
Multiply by a fixed smooth cutoff in $(c_1/V_1,c_2/V_2)$ equal to
one on the required compact set away from the axes, and expand in
a Fourier series in these two variables on a larger box independent
of $(h,\xi)$ throughout the block. After
grouping the factorizations of $m$, the coefficients $d_\ell(m)$,
including the shift weights, satisfy for each fixed $a$
\[
             |d_\ell(m)|\ll_{\eta,a} H^\eta(1+|\ell|)^{-a}
             \qquad(\ell\in\ZZ^2).
\]
They are independent of $i$. Set $v_\ell(m)=d_\ell(m)/M$ on
the retained products and zero elsewhere. The count gives
$\sum_\ell\|v_\ell\|_2\ll H^\eta$. The leading sum divided by
$D^{5/3}$ is $A\sum_\ell e^{i\theta_{i\ell}}(Uv_\ell)_i$
with real $\theta_{i\ell}$. On the selected cells we obtain
\[
 \frac{(\sum_i r_{c_i}^2)^{1/2} D^{-4\eta}}{\log^2 H}\ll
     A\sum_\ell\|Uv_\ell\|_2\ll A H^\eta\|U\|_{\rm op}.
\]
Squaring and using $D^{8\eta}\log^4 H\le H^{10\eta}$ gives
\begin{equation}\label{necessary}
  A^{-2} H^{-12\eta}\sum_i r_{c_i}^2\ll\|UU^*\|_{\rm op}.
\end{equation}
The order of the two operations matters. Estimating each shift
separately in \eqref{diffavg} would allow signs depending on the
center, destroying the common coefficient vectors.

\subsection{The zero vector and the nonzero vectors}

We bound the norm of $G=UU^*$ by its maximum absolute row sum.
Write $c_i,c_j$ for two grid centers in this group and put
\[
 t_r'=|c_{ir}-c_{jr}|U_r/N,\qquad T_r=\max(1,t_r').
\]
The parameters $t_1',t_2'$ need not be comparable. We claim that
for every fixed integer $a\ge2$,
\begin{equation}\label{edge}
 |G_{ij}|\ll_a (T_1T_2)^{-a}+\frac{\sqrt{T_1T_2}}{M^2}.
\end{equation}
The first term comes only from the zero vector in Poisson
summation. It will be summed on the grid. The second will be
absorbed using the size of the original square of side $D$.

To prove the claim, consider the phase
$p_r(u)=F_r(c_{ir},M_r u)-F_r(c_{jr},M_r u)$ on the signed
support of the rescaled cutoff. Omitting the coordinate index,
the branch in \eqref{exactphase} satisfies
\[
 F_m=-2\pi y,\quad \partial_s F_m=\frac1{m(2y+1)},\quad
 F_{mm}=-\frac{s}{m^2(2y+1)},\quad
 \partial_s F_{mm}=-\frac{1-s/(\pi m)}{m^2(2y+1)^3}.
\]
Here $s$ denotes a scalar parameter between the two centers
in that coordinate. Its sign is fixed and $m/s<0$, with
$|m/s|\asymp (U_r/N)^2=o(1)$. Both mixed derivatives have
fixed sign. The mean value theorem gives
$|p'_r|, |p''_r|\asymp t_r'$ when $t_r'>0$. All positive-order
derivatives are $O_j(t_r')$ by differentiating $\partial_s F_m$
using $2y+1=\pm\sqrt{1-2s/(\pi m)}$. At $t_r'=0$ the difference
vanishes identically.

Apply Poisson summation to the smooth product weight $\omega^2$
on $\mathfrak d_K^{-1}$. The dual lattice is $\fO$. The Jacobian
$M_1M_2$ cancels the normalization $M^{-2}$, leaving a fixed
covolume factor. At $z\in\fO$ the integral factors into two
one-dimensional integrals with phases $p_r(u)-2\pi M_r z_r u$.
The $r$th integral is
\[
       \ll_a T_r^{-1/2}(1+M_r|z_r|/T_r)^{-a}.
\]
Indeed for $t_r'\le1$ use the trivial bound in the central range.
For $t_r'>1$ the interval on which the absolute first derivative
is at most $\sqrt{T_r}$ has length $O(T_r^{-1/2})$ by curvature.
Apply the first derivative test on each side.
For $M_r|z_r|$ larger than a sufficiently large multiple of $T_r$,
integrate by parts $a+1$ times. At $z=0$ the separate lower
bounds for $|p'_r|$ give $O_a((T_1T_2)^{-a})$ for the product,
using the trivial bound for any coordinate with $t_r'\le1$.

Count the nonzero dual vectors in centered rectangles of radii
$2^{n_r}T_r/M_r$, $n_r\ge0$. There are
$O(2^{n_1+n_2}T_1T_2/M^2)$ of them, even if one radius is
less than one. Summing the integral bounds over the associated
dyadic shells proves \eqref{edge}. An extra constant in this
nonzero count would lose the first derivative saving at zero.

For the zero term the grid has mesh $J=N/Q$, with at most one
row per center. Extending a row sum to the whole grid gives
\begin{equation}\label{gridprice}
 \sum_j (T_1T_2)^{-2}
 \ll \prod_{r=1}^2\big(1+Q/U_r\big)\ll b^{-2}.
\end{equation}
For the second term, $T_r\ll D U_r/N$, since the centers differ
by $O_\chi(D)$ and $D U_r/N\gg N/Q\gg1$. Consequently
\begin{equation}\label{edgeprice}
 A^2\frac{\sqrt{T_1T_2}}{M^2}
    \ll \frac{A^2}{M^2}\frac{Dq}{N}
    =H^{-\kappa}b^3 .
\end{equation}
These two bounds handle the diagonal, nearby centers and all
directions of separation in the same matrix.

\subsection{Summing the populations}

Write $n$ for the number of selected centers in this shift block.
From \eqref{necessary}, \eqref{edge}, \eqref{gridprice} and
\eqref{edgeprice},
\[
 H^{-12\eta}\sum_i r_{c_i}^2
 \ll A^2 b^{-2}+n H^{-\kappa} b^3 .
\]
Since $n\le\sum_i r_{c_i}\le\sum_i r_{c_i}^2$ and $b\ll1$, the
last term is absorbed. Thus
\[
 \sum_i r_{c_i}\ll H^{12\eta+2\kappa}(V/D)^2 b^4.
\]
Sum over the $O(\log^2 H)$ shift blocks and the fixed number
of ideal classes and sign choices to obtain \eqref{blocknew}.
This is where the factor $r_c$ on the left of \eqref{cell}
pays for all detections in an occupied cell. Choosing a single
detection there would only have counted occupied cells.

There are $O((1+P/D)(1+H/D))$ original squares. For each
choice of the two dyads and signs their total is at most
\begin{equation}\label{longprice}
 \ll H^{4\kappa}\left((H/X)^3+PH^3/X^4\right)
 \ll H^{4\kappa} X^{2/3},
\end{equation}
since $D\ge X$, $X\le H$, $H^3\le X^{11/3}$ and
$PH^3\le X^{20/9+22/9}$. Combining \eqref{shortprice},
\eqref{lowprice} and \eqref{longprice}, the detecting dyads,
signs, parameter dyads and lists cost at most
$O_\kappa(H^{2\eta}\log^4 H)$ further. This gives
$O_\kappa(H^{7\kappa}X^{2/3})$ in all. Take $7\kappa<\eps$ and
put $\xi=\eta$. This proves \eqref{newrange}.

\section{Short heights by angular spacing}
For polynomial scales we need very little height. We give a direct
argument to avoid any assumptions on zero-free regions. Here
$P\ge H\ge1$. For every fixed $1/2<\sigma<1$ we claim
\begin{equation}\label{shortrect}
 N(\sigma;P,H)\ll_\eps H P^{4(1-\sigma)/(3-2\sigma)+\eps}.
\end{equation}

\begin{lemma}\label{mean}
For $\NmA\asymp Z\ge1$ and $|a_\fa|\ll_\eps Z^\eps$ for every
$\eps>0$, uniformly in real $v$,
\[
 \sum_{1\le k\le P}
    \left|\sum_\fa a_\fa\chi^k(\fa)(\NmA)^{-1/2-iv}\right|^2
          \ll_\eps Z^\eps(P+Z).
\]
\end{lemma}
\begin{proof}
Split into ideal classes. In each, multiply by a fixed integral
ideal $\fb$ so $\fa\fb=(\alpha)$ and choose generators with both
absolute embeddings comparable to $\sqrt Z$ by reduction by units.
Split by signs and into intervals of length less than $\pi$ in
$u_\alpha=\tau\log|\alpha_1/\alpha_2|$. The number of pieces is
bounded, so Cauchy--Schwarz reduces matters to one piece. By
\eqref{infty} the $k$ dependence there is $e^{ik u_\alpha}$
up to a common unit scalar.

Group generators on the same ray in an integral basis. Distinct
rays have angles $u_\alpha$ separated modulo $2\pi$ by $\gg 1/Z$.
Indeed their embedding determinant is at least the lattice
covolume in absolute value, whereas it is $O(Z|u_\alpha-u_\beta|)$
by the fixed signs and bounded ratios. A primitive vector of
supremum norm $h$ has $O(\sqrt Z/h)$ multiples here, and there
are $O(h)$ such vectors at each integer $h\ll\sqrt Z$. Thus the
sum of the squared group sizes is $O(Z\log(2Z))$. The squared
norm of the grouped coefficients is $\ll_\eps Z^\eps$ after
the normalization by the square root of the norm.
The additive large sieve now proves the assertion. Directly,
majorize the $k$ sum by a smooth nonnegative cutoff at scale $P$.
Poisson summation bounds its kernel by
$O(P(1+P\,{\rm dist}(u-u',2\pi\ZZ))^{-2})$, with row sums
$O(P+Z)$ by separation.
\end{proof}

\begin{proof}[Proof of \eqref{shortrect}]
Apply Lemma~\ref{detect} with $P$ as common upper bound, taking
$\eta$ small relative to $\sigma-1/2$. Use the lists of
Section~\ref{recsec} and group by dyad and coefficient choice.
Raise the detector to the least positive power giving
$Z=D^{j_0}\ge Y=P^{1/(3-2\sigma)}$. Then $Z\le Y^2$ since
$1+\eta<2/(3-2\sigma)$, and $j_0=O_\eta(1)$.
Use the preceding lemma with the coefficients of \eqref{raised}
multiplied by $(\NmA/Z)^{1/2}$, which are $\ll_\eps Z^\eps$
by the divisor bound. To sum over separated ordinates at each
$k$, remove $Z^{-iv}$ and integrate the square of the resulting
sum and of its derivative on disjoint intervals of radius $1/2$.
This bounds the values at the centers by the one-dimensional
Sobolev inequality. Differentiation only inserts
$-i\log(\NmA/Z)=O_\eta(1)$. The total range of integration has
length $O(H+P^\eta)$. Hence the count in a group is bounded by
\[
 H P^{O(\eta)+O(\eps)} (P+Z)Z^{1-2\sigma}
 \le H P^{O(\eta)+O(\eps)}
           (P Y^{1-2\sigma}+Y^{4-4\sigma}).
\]
Both terms have the desired exponent. Sum the lists and groups
and decrease the auxiliary losses.
\end{proof}

\section{Application to the signed prime-factor average}
\label{application}

Fix $a,u,\omega$ as in \cite[Section 1]{J}. Thus $u$ is a unit of
$K$, $a>\max_\iota|\iota u|$ is odd with prime factors $1\bmod4$,
and $a^2+u^2\notin4\OO_{K,\pp}$ for $\pp\mid 2$.
One may take $u=1,a=5$. Write $A_M$ for the integer nearest to
$M^2$ congruent to $1\bmod4$, with ties down. Draw $b_1,b_2$
independently as $A_M+4x$ with $x\in\fO$ of weight
$\omega(x/M^{15/8})$ in the two real embeddings. The fixed
function $\omega$ is smooth, nonnegative, positive near zero,
compactly supported and invariant under exchange of the coordinates.

For a split rational prime $p$ with $p\fO=\pp\overline\pp$ set
\[
   y_p=\frac{\log p}{\sqrt M}\,w(p/M)
                \left(\chi^k(\pp)+\chi^k(\overline\pp)\right).
\]
The weights are real by triviality on rational ideals. Let $L(N)$
denote the logarithm of the prime divisor of $N$ exceeding $M^{25/4}$,
or zero if there is no such divisor. The sum over ordered pairs is
\begin{align*}
 \bR_k(M)&=\sum_{p\ne q} y_p y_q\,\EE[L(N_+)-L(N_-)],\\
 N_\pm&=\left|\Nm_{K(i)/\QQ}
             \big((a+iu)p b_1\pm(a-iu)q b_2\big)\right|.
\end{align*}
Only split primes in $(M/2,M]$ are used and $N_\pm\ll M^{12}$,
so at most one prime is retained per sign. This is exactly the
experiment in \cite{J}, with no period averaging.

\begin{lemma}\label{apply}
Assume $k\le P$, $H\ge P^\xi$ for some fixed $\xi>0$, and $L_k$ has no zero with $\beta\ge\sigma$
and $|\gamma|\le H$, for fixed $1/2<\sigma<1$.
For $P^b\le M\le P^A$ we then have
\begin{equation}\label{app}
                  \bR_k(M)\ll M^{2\sigma-1}\log^2(2PH)
\end{equation}
uniformly, with constants allowed to depend on $b,A,w,\xi$ and the
fixed data. If
\begin{equation}\label{gevrey}
 |\widehat w(u+iv)|\ll\exp(-c_0|v|^\alpha),
 \qquad 0\le u\le1,\quad 0<\alpha<1,\quad c_0>0 ,
\end{equation}
the same estimate holds for $P^b\le M\le\exp(c_1 H^\alpha)$
with $c_1>0$ sufficiently small.
\end{lemma}
\begin{proof}
Use Theorem A and the Fourier representation in \cite{J}. With
a fixed finite positive measure $\nu$ having an exponential
moment one has
\[
 \bR_k(M)+k_0 Q
   =\bJ+O(M^{-1/4+\eps}(\bJ+Q)),\quad Q\ll\log M,
 \quad
 \bJ=\int_\RR\left|\sum_p y_p(p/M)^{iv}\right|^2\dd\nu(v),
\]
where $k_0=4\log a$ and $Q=\sum y_p^2$. The bound on $Q$ follows from the Chebyshev
estimate, uniformly in $k$. The transfer is uniform in the
weights. We may fix $\eps=1/20$ in its error term.

For $|v|\le H/2$ the explicit formula gives
\begin{equation}\label{ef}
 \sum_p y_p(p/M)^{iv}
   =-M^{-1/2}\sum_\rho M^\rho \widehat w(\rho+iv)
        +O_w(1+M^{-1/2}\log(2PH)).
\end{equation}
Indeed insert prime powers of ideals using the logarithmic
derivative of $L_k$. Inert primes and higher powers cost
$O(\sqrt M)$ before normalization. On moving to the line
$\re s=-1/2$, the new integral costs
$O_w(M^{-1/2}\log(2PH))$ before normalization by the functional
equation and Stirling's estimate there. Trivial zeros crossed have
real part zero and contribute $O_w(1)$, uniformly since the two
real gamma factors have bounded multiplicities. The horizontal
edges may be placed at distance $\gg1/\log(2+k+|t|)$ from the
neighboring ordinates by the local zero count. The standard local
partial fraction bound for the logarithmic derivative is then
$O(\log^2(2+k+|t|))$ there, so the edges disappear.
Here $\widehat w(s)=\int_0^\infty w(v)v^s\dd v/v$.

The part with $|\gamma|\le H$ in \eqref{ef}, after normalization,
is $\ll M^{\sigma-1/2}\log(2PH)$ by rapid decay and the
unit-interval zero count. The rest is
$O_{w,D,\xi}(M^{1/2} H^{-D})$ for every fixed $D>0$, since
$|\gamma+v|\ge|\gamma|/2$ there. Under \eqref{gevrey} this
improves to $O(M^{1/2}\exp(-c_2 H^\alpha))$ for some $c_2>0$.
The integral for $|v|>H/2$ costs $O(M e^{-c_3 H})$ by the
trivial estimate for the prime sum and the exponential moment.
The stated ranges now give \eqref{app}, using the negative diagonal
and taking $c_1$ small in the second case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{b}]
For \eqref{signed} take $\sigma=(1+\lambda)/2$, $H=P^\xi$ with
$\xi>0$ sufficiently small in terms of $\eps$. Equation
\eqref{shortrect} costs $O_\eps(P^{1-\lambda/(2-\lambda)+\eps})$
exceptional powers because
$4(1-\sigma)/(3-2\sigma)=1-\lambda/(2-\lambda)$.
Apply Lemma~\ref{apply}.

For \eqref{example} take $H=P^{3/2}$ and $\sigma=83/100$.
Theorem~\ref{a} gives the two exponents $68/71$ and $133/142$
in terms of $P$. For the second assertion of part 2 take
$\sigma=19/23+\eta/4$ with $\eta$ sufficiently small and use
Corollary~\ref{range}. In both cases choose $\alpha<1$ with
$3\alpha/2>a_0$. For \eqref{long} take
$\max(1,a_0)<a<11/6$, $H=P^a$, and choose $\alpha<1$
with $a\alpha>a_0$.

To construct \eqref{gevrey}, sum independent uniform variables on
$[-c_j,c_j]$ where $c_j=cj^{-1/\alpha}$ and $c$ is small. Translate
this sum into $(-\log 2,0)$. Each factor in the Fourier product
for the unshifted sum satisfies
\[
 |\operatorname{sinc}(c_j(v-iu))|\le
 e^{c_j}\min(1,(c_j|v|)^{-1})\qquad(0\le u\le1).
\]
The envelopes have bounded product since $\sum c_j<\infty$.
The minimum is at most $1/2$ for $j\le c'|v|^\alpha$ with $c'$
small. Thus the translated law has a smooth density $g$ and
$w(t)=g(\log t)$ satisfies \eqref{gevrey}.
Now use Lemma~\ref{apply} and, for part 3,
the last part of Corollary~\ref{range}. Since $M\ge P^b$, the
factor $\log^2(2PH)$ can be absorbed into any fixed positive
power of $M$ in these ranges.
\end{proof}

For $1<r<2$ we may also require $\sum_{j\in\ZZ}w(t/r^j)=1$.
Convolve the untranslated density, with support sufficiently small,
with the indicator of a length $\log r$ interval inside $(-\log 2,0)$.
Its translates tile the line up to endpoints. Convolution removes
the endpoints and preserves \eqref{gevrey}. The application itself
uses only Theorem A of \cite{J}.

\end{document}